\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={Peter Graham},
  pdftitle={Proof of a conjecture of Hare and Jankauskas on counting zeros of Newman polynomials}}
\newtheorem{connectingstep}{Connecting step}
\newtheorem{proposition}{Proposition}
\newcommand{\tr}{^{\mathsf T}}
\title{Proof of a conjecture of Hare and Jankauskas on counting zeros of Newman polynomials}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 30, 2026}

\begin{document}
\maketitle
\begin{abstract}
For $n\ge21$ with residue $1,7,15,21,25$ or $27$ modulo $30$,
no polynomial of degree $n$ with coefficients $0$ or $1$, constant
term $1$ and no zero on the unit circle has exactly two zeros in
the open unit disk, counted with multiplicity.
Reversal also rules out exactly $n-2$ such zeros.
Together with the constructions of Hare and Jankauskas, this proves
their conjecture that these are the only exceptions among counts
$2$ through $n-2$ for Newman polynomials of all degrees $n\ge21$
with no zero on the unit circle.
We use the Schur--Cohn quadratic form to restrict both ends of the
coefficient sequence to eventually periodic patterns.
By inserting coordinates, we extend vectors that rule out early
departures from these patterns to rule out arbitrarily late ones.
Lean checks this reduction to finitely many tests, which two
independent programs verify in exact arithmetic.

This work has not yet been reviewed by experts. The proofs, computations,
Lean formalizations, code and text across this series of AI-assisted
mathematics papers were produced by AI models from OpenAI, Anthropic
and Google, working under the author's direction.
\end{abstract}
\medskip
\noindent\textit{MSC 2020:} 11R09, 26C10. \textit{arXiv subject:} math.NT.

\section{Introduction}

A Newman polynomial is a polynomial
$f(z)=\sum_{i=0}^n a_i z^i$ with $a_i\in\{0,1\}$ and $a_0=a_n=1$.
Call $(k,n)$ admissible if some such $f$ has no zero on the unit circle
and exactly $k$ zeros in the open unit disk, counted with multiplicity.
For example, in degree $21$ all counts from $3$ to $18$ occur, but
$2$ and $19$ do not.

Put $E=\{1,7,15,21,25,27\}$ and write $n\bmod 30$ for the least
nonnegative residue. Hare and Jankauskas~\cite[Theorems 2.1, 2.3, 2.4
and Conjecture 2.5]{HJ} proved admissibility for $3\le k\le n-3$
when $n\ge7$. For $k=2,n-2$ they proved it for $3\le n\le20$ and for
$n>20$ with $n\bmod 30\notin E$. For $2\le k\le n-2$ they found all exceptions
through degree $35$. They conjectured that for $n\ge21$ and $2\le k\le n-2$,
$(2,n)$ and $(n-2,n)$ with $n\bmod 30\in E$ ``form the complete set''
of exceptions.

We prove the missing exclusions (Theorem~\ref{thm:main}) and deduce
the classification (Theorem~\ref{thm:classification}). Both use the
finite checks in Proposition~\ref{prop:checks}.

\begin{connectingstep}[Theorem 1]\label{thm:main}
If $n\ge21$ and $n\bmod 30\in E$, neither $(2,n)$ nor $(n-2,n)$
is admissible.
\textup{This follows by applying Proposition~\ref{prop:exclusion}
to the tests verified in Proposition~\ref{prop:checks}.}
\end{connectingstep}

\begin{connectingstep}[Theorem 2]\label{thm:classification}
For $n\ge21$ and $2\le k\le n-2$, the pair $(k,n)$ fails to be
admissible if and only if $n\bmod 30\in E$ and $k\in\{2,n-2\}$.
\textup{Apply Proposition~\ref{prop:classification} with
Proposition~\ref{prop:checks} and Theorems 2.1 and 2.3 of Hare and Jankauskas.}
\end{connectingstep}

\paragraph{Proof idea.}
Suppose $n$ is as in Theorem~\ref{thm:main} and a Newman polynomial
$f$ of degree $n$ has no zero on the unit circle and exactly two zeros
in the open unit disk, counted with multiplicity.
Its Schur--Cohn form is nonsingular with two negative eigenvalues.
The end coefficients alone can force the form to be nonpositive on a
three-dimensional subspace, a contradiction. For $n\ge71$ the initial
test restricts the first 56 bit pairs to prefixes of eventually periodic
patterns.
We must rule out a first departure at any position $56\le k\le n-16$.
A common multiplier reduces the pattern to two polynomials of degree
at most eight, leaving a gap of zeros before the proposed departure.
We can lengthen the gap while preserving nonpositivity on a
three-dimensional subspace, so only bounded gaps need testing.
Overlap then forces $f(-1)\le0$, whereas
our hypotheses imply $f(-1)>0$.

\section{Reduction to finite tests}\label{sec:reduction}

\begin{proposition}\label{prop:exclusion}
Assume conditions (S) and (I) of Section~\ref{sec:ends} and (D) of Section~\ref{sec:gap}.
If $n\ge21$ and $n\bmod 30\in E$, neither $(2,n)$ nor $(n-2,n)$
is admissible.
\end{proposition}

Suppose first that $(2,n)$ is admissible under these hypotheses.
Fix a polynomial $f$ witnessing this and put $b_i=a_{n-i}$.
We have $f(-1)>0$. Indeed $f(0)=1$, there are no positive real zeros,
and nonreal zeros occur in conjugate pairs. Thus the number of zeros in $(-1,0)$ is even, counting multiplicity.

\subsection{A test on both ends}\label{sec:test}

The reciprocal $f^*(z)=z^n f(1/z)$ is coprime to $f$. Otherwise their
monic gcd over $\mathbb Q$ is integral and its roots are closed under
inversion with multiplicity. Let $d$ count the roots of the gcd inside the
disk, with multiplicity. Then $1\le d\le2$ and the gcd has degree $2d$.
The quotient of $f$ by the gcd has
positive degree and constant term $\pm1$. The product of its root
moduli is one, so at least one of its roots is inside. Hence $d=1$.
The roots of the gcd are then real, since a nonreal conjugate pair
related by inversion would lie on the circle. Write them as $r,1/r$
with $|r|>1$. For $|z|\ge2$ the leading term dominates the sum of the
other terms in modulus, so $|r|<2$. This gives
$2<|r+1/r|<5/2$, impossible for an integer.

For two binary strings $a,b$ of length at least $j$, call the sequence
of bit pairs $(a_i,b_i)$ for $0\le i<j$ the length-$j$ prefix. For any two integer strings put
\[
 T_j(a)_{il}=\begin{cases}a_{i-l}&l\le i,\\0&l>i,\end{cases}
 \qquad H_j=T_j(a)T_j(a)\tr-T_j(b)T_j(b)\tr,\quad 0\le i,l<j.
\]
For our two ends the Schur--Cohn form $H_n$ is nonsingular with two
negative eigenvalues. To see the sign convention, $H_n$ is the coefficient
matrix in $z,\bar w$ of
\[
 \frac{f(z)\overline{f(w)}-f^*(z)\overline{f^*(w)}}{1-z\bar w}
 =\sum_{i=1}^n (|r_i|^2-1)P_i(z)\overline{P_i(w)},
 \qquad P_i(z)=\prod_{l<i}(z-r_l)\prod_{l>i}(1-\bar r_l z),
\]
where $r_1,\ldots,r_n$ are the roots. The equality follows by telescoping
the products. In a relation among the $P_i$, evaluation at $r_1$
kills all terms except the first, by coprimality and reality of $f$.
Divide the remaining relation by $z-r_1$ and repeat. Thus the $P_i$
are independent even for repeated roots, proving the assertion by
congruence.

Consequently no $H_j$ for $j\le n$ can be nonpositive on a
three-dimensional subspace, since it is a leading submatrix of $H_n$.
A certificate at length $j$ is a $j\times3$ real
matrix $P$ satisfying
\[
 \det(P\tr P)>0,\qquad P\tr H_j P\ \text{diagonal with each diagonal entry}\ \le0.
\]
We say a pair is \emph{rejected through length $N$} if it has such a
certificate at some $j\le N$. Its columns are independent, and extending
them by zeros works for every continuation.

\subsection{The possible ends}\label{sec:ends}

The first four words $(u,x,v,y)$ in each row of Appendix~\ref{app:rows} prescribe two
infinite words $uxxx\cdots$ and $vyyy\cdots$. Read them as series
$U,V$ in increasing order of exponent. The two repeating blocks have the same
length $p=|x|=|y|$. For rows 0 and 1 we also allow the shifted pair
$(1+z^d)(U,V)$ for every positive odd integer $d$. The original series
are supported on even exponents, so these sums are binary. For example,
row 0 starts with $U=1+z^2+z^6+z^{10}+\cdots$ and $V=1$.
Let $G_j$ consist of the length-$j$ prefixes of these sequences of bit pairs.

Our first two conditions are as follows.
\begin{itemize}
\item[(S)] For every Newman polynomial of degree $21\le n\le70$ with
$n\bmod30\in E$, its coefficients paired with their reversal are
rejected through length $n$ or its value at $-1$ is nonpositive.
\item[(I)] Every binary prefix of length 71 starting with $(1,1)$
is rejected through length 71 or begins with a member of $G_{56}$.
\end{itemize}
For our polynomial no rejection is possible by Section~\ref{sec:test}.
Thus (S) rules out $n\le70$ since $f(-1)>0$. For $n\ge71$, (I) gives
the length-56 prefix in $G_{56}$.

\subsection{Normalizing a departure}

Suppose the length-$k$ prefix belongs to $G_k$ but the length-$(k+1)$
prefix does not belong to $G_{k+1}$, where $56\le k\le n-16$.
Choose any pattern representing the length-$k$ prefix.
If there is no shift or it starts at
$d\ge k$, call the prefix plain and set $d=0$. Otherwise the prefix
is shifted and $0<d<k$.
The bit pair at index $k$ differs from the prediction. For a plain prefix
of row 0 or 1 with $k$ odd, the bit pair $(1,1)$ is also impossible, since it starts a
shift at $k$.

Let $D=1$ in the plain case and $D=1+z^d$ otherwise. Multiply $f$ and $f^*$ by $M=(1-z^p)/D$. This replaces $H_j$ by
$T_j(M)H_j T_j(M)\tr$, an invertible congruence since $M(0)=1$.
Modulo $z^{k+16}$ the resulting pair is
\[
 (A+z^kR,B+z^kS),\qquad (A,B)=(1-z^p)(U,V).
\]
Here $A,B$ have degree at most eight. Form two polynomials whose
coefficients, indexed from zero, are the actual minus predicted bits
at positions $k$ through $k+15$. Multiplying them by $M$ modulo
$z^{16}$ gives $R,S$.

For now let $L$ be any positive multiple of $p$. Put $\ell=56+((k-56)\bmod L)$. Take $d'=d$ for $d<16$.
Otherwise choose $d'\in\{17,19\}$ congruent to $d$ modulo four.
If the same 16 actual bit pairs are used at $\ell$
with shift $d'$, we get exactly the same $R,S$. Indeed $p\mid L$, and
the unshifted parts are already periodic. For a shifted prefix $p=4$,
and both $k-d$ and $\ell-d'$ are at least one, where periodicity has
begun. The option of starting a shift is preserved, and the multiplier
is unchanged modulo $z^{16}$.

\subsection{Lengthening the gap}\label{sec:gap}

We show how to carry a certificate for the normalized pair from gap
position $\ell$ to position $k$. For $t\ge56$ and a vector $w$ of
length $t+16$, extended by zeros, put
\[
 F_i(A,R,t,w)=\sum_{h=0}^8 A_h w_{i+h}+\sum_{h=0}^{15}R_h w_{i+t+h}.
\]
The normalized form at $t$ is
$\sum_{i\ge0}(F_i(A,R,t,w)^2-F_i(B,S,t,w)^2)$.
Insert $L$ coordinates just before $w_{24}$, keeping the old entries
in order, to form $w'$. For $i<16$ the low indices end at 23 and the
high indices move by $L$, so replacing $(t,w)$ by $(t+L,w')$ preserves
these terms. For $i\ge16$ the high entries vanish. All terms from
$i=24$ onwards reappear unchanged starting at $24+L$.

The local sum is the sum over $16\le i<24$ of the differences of
squares above with $R=S=0$. Its counterpart after insertion runs
over $16\le i<24+L$. We allow either no restriction on a sequence $w$
or the single constraint
\[
 w_{24}-w_{25}+w_{27}-w_{28}=0.
\]

\noindent\textbf{(D)} For each row there exist a multiple $L$ of $p$
with $1\le L\le30$, a real linear map from real sequences to real
sequences whose first $L$ output entries are inserted, and a choice
of restriction as above, satisfying both requirements below.
\begin{itemize}
\item For every real sequence satisfying the restriction, insertion
preserves the local sum and the restriction.
\item For each $56\le\ell<56+L$ allow $d'=0$ and, in rows 0 and 1,
also every positive odd $d'\le19$. For each such $d'$ consider
all strings of 16 bit pairs starting at $\ell$. Omit those beginning
with the predicted pair and, if $d'=0$ in row 0 or 1 with $\ell$ odd,
also those beginning with $(1,1)$.
In every other case the normalized pair
$(A+z^\ell R,B+z^\ell S)$ obtained from these bits at $\ell$ with
shift $d'$ is rejected through length $\ell+16$ by columns satisfying
the restriction after zero extension.
\end{itemize}

Choose these data for our row. The insertion is injective since
deleting the inserted entries recovers $w$. Thus it carries any
nonpositive three-space satisfying the restriction to another such
space for the form with the longer gap.
By (D) we can take the three certificate columns for our normalized
departure and pad them by zeros to length $\ell+16$. After $(k-\ell)/L$ insertions, congruence gives
a three-dimensional subspace on which $H_{k+16}$ is nonpositive.
Since $k+16\le n$, this contradicts Section~\ref{sec:test}.
Thus no first departure occurs for $56\le k\le n-16$. Starting
from the length-56 prefix in Section~\ref{sec:ends}, induction gives
that the length-$(n-15)$ prefix belongs to $G_{n-15}$.

\subsection{The overlap}

For $16\le i\le n-16$ the two prescriptions must agree at $a_i=b_{n-i}$.
For a plain prefix we are past both initial strings. For each residue
of $n$ modulo $120$ reducing into $E$, compare the two periodic bits for
$i=16,\ldots,23$. This covers a full period since $p\le8$ and $p\mid120$. The table leaves just
row 14, which forces $f=1+z+z^3+\cdots+z^n$ since $n$ is odd.
This contradicts $f(-1)>0$.

For a shifted prefix choose $j=17$ or $19$ so that $n-j\equiv2\pmod4$.
Then $b_j=a_{n-j}=1$ by the even part of $U$, so $d\le j$.
Every even index $i$ with $a_i=1$ now gives an odd index $i+d\le n$
with $a_{i+d}=1$. For $i<16$ this follows from the front pattern
since $i+d\le34$. Otherwise $b_{n-i}=1$ is at an odd index of the
back pattern, so it comes from the even index $n-i-d$ of $V$.
Thus $b_{n-i-d}=1$ as claimed. This injection gives $f(-1)\le0$,
again impossible.

Finally inversion sends the roots of $f$ to those of $f^*$ with
multiplicity. There are no zeros at zero or on the circle, so reversal
interchanges counts $2$ and $n-2$. \hfill$\square$

\begin{proposition}\label{prop:classification}
Assume conditions (S) and (I) of Section~\ref{sec:ends} and (D) of Section~\ref{sec:gap}.
Assume also Theorems 2.1 and 2.3 of Hare and Jankauskas.
For $n\ge21$ and $2\le k\le n-2$, the pair $(k,n)$ fails to be
admissible if and only if $n\bmod 30\in E$ and $k\in\{2,n-2\}$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:exclusion} rules out the stated pairs. Hare and
Jankauskas give every other pair in the range by Theorem 2.1 for
$3\le k\le n-3$ and Theorem 2.3 for the two remaining counts.
\end{proof}

\section{Verification and reproducibility}\label{sec:check}

\begin{proposition}\label{prop:checks}
Conditions (S), (I) and (D) hold. In (D) one may take the lengths
and recurrences in Appendix~\ref{app:rows} and impose the constraint
only in row 15. Both searches give integer certificates, and every
departure branch ends by the tenth bit pair.
\end{proposition}

\begin{proof}
Start with $(1,1)$ and discard a prefix when given a certificate.
At each remaining prefix of length $j$ make the following checks
and, if $j<71$, try all four next bit pairs.
For $21\le j\le70$ with $j\bmod30\in E$ and $a_i=b_{j-i}$ for
$1\le i<j$, append a final $1$ to $a$ and check that its alternating
sum is nonpositive. This gives (S). At length 71 check membership
of the length-56 prefix in $G_{56}$ for (I).

For (D) check $p\mid L$ and $1\le L\le30$ in each row. For the
tabulated $q(z)=\sum_{h=0}^g q_h z^h$, start with $s_i=w_{24+i}$
for $0\le i<g$ and use $\sum_{h=0}^g q_h s_{i+h}=0$ for $i\ge0$.
Insert $s_0,\ldots,s_{L-1}$, all zero if $g=0$. This map is linear
with integer coefficients since $|q_g|=1$. Compare the local sums
as symmetric matrices in $w_{16},\ldots,w_{31}$. In row 15 eliminate
$w_{24}$ by the constraint and check that insertion preserves it.
For each $\ell,d'$ in (D) try all allowed first pairs. After $h$ pairs
test for a certificate at length $\ell+h$ using the first $h$
correction coefficients and enforcing the column restriction.
If necessary try all four next pairs. Each certificate covers every
completion to 16 pairs since later bits cannot alter these coefficients.

Independent Python and C++ checkers reconstruct both trees, checking
all continuations, the matrix products and determinants, and the
22 insertion identities in exact arithmetic. They agree on 106,691
discarded prefixes in the first tree and 5,360 in the second.
The short cases include degrees $21,25,27,31$.
\end{proof}

In \texttt{Endpoint.lean}, \texttt{HJ.exclusion} and
\texttt{HJ.classification} prove Propositions~\ref{prop:exclusion}
and~\ref{prop:classification} respectively. Both take
\texttt{HJ.Cases.Inputs} as a hypothesis. Its three fields \texttt{short}, \texttt{initial} and \texttt{cases}
are (S), (I) and (D), respectively.
The classification also takes \texttt{HJ.Cited}, the two existence
theorems. In both statements \texttt{HJ.admissible} counts complex
roots of modulus less than one with multiplicity and requires
nonvanishing on the circle. The proofs use only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Lean checks the
reduction, including overlap and reversal. The correspondence between
programs and hypotheses was checked by inspection. Lean proves neither
that correspondence nor the cited theorems. The applications of
Proposition~\ref{prop:checks} in Theorems~\ref{thm:main}
and~\ref{thm:classification} are outside Lean.

The \href{https://github.com/6/clank-lab/tree/newman-zeros-v1/results/newman-zeros}{accompanying files}
give instructions under ``Check it.'' The certificate replay including negative tests
took about 37 CPU seconds and Lean with cached dependencies about 75.

\clearpage
\begin{appendices}
\section{Pairs of words and insertion rules}\label{app:rows}

The words $u,v$ start at index zero. Repeat $x,y$ immediately after
them. The last two columns give the insertion length and the polynomial
of the recurrence. Rows 0 and 1 also allow a copy shifted by a
positive odd number of positions (Section~\ref{sec:ends}).
Our insertion for row 15 uses the constraint in Section~\ref{sec:gap}.

\begin{center}
\begin{tabular}{rllllrl}
\toprule
Row & $u$ & $x$ & $v$ & $y$ & $L$ & $q(z)$\\
\midrule
0 & \texttt{1} & \texttt{0100} & \texttt{1} & \texttt{0000} & 4 & $1$\\
1 & \texttt{1} & \texttt{0100} & \texttt{1} & \texttt{0001} & 4 & $1-z^4$\\
2 & \texttt{1} & \texttt{01100} & \texttt{1} & \texttt{00000} & 10 & $1+z$\\
3 & \texttt{1} & \texttt{0110} & \texttt{1} & \texttt{0000} & 12 & $1+z^3$\\
4 & \texttt{1} & \texttt{011100} & \texttt{1} & \texttt{000000} & 6 & $1+z+z^2$\\
5 & \texttt{1} & \texttt{0110} & \texttt{1} & \texttt{0011} & 4 & $1-z^4$\\
6 & \texttt{1} & \texttt{01100} & \texttt{1} & \texttt{10001} & 5 & $1-z^5$\\
7 & \texttt{1} & \texttt{011100} & \texttt{1} & \texttt{110001} & 6 & $1-z^6$\\
8 & \texttt{1} & \texttt{10010} & \texttt{1} & \texttt{00000} & 30 & $1+z^3$\\
9 & \texttt{110} & \texttt{01} & \texttt{100} & \texttt{00} & 12 & $1-z^2+z^4$\\
10 & \texttt{110} & \texttt{01} & \texttt{100} & \texttt{01} & 2 & $1-z^2$\\
11 & \texttt{1} & \texttt{10010} & \texttt{1} & \texttt{00101} & 5 & $1-z^5$\\
12 & \texttt{1} & \texttt{10} & \texttt{1} & \texttt{00} & 2 & $1$\\
13 & \texttt{1101} & \texttt{10} & \texttt{1001} & \texttt{00} & 2 & $1$\\
14 & \texttt{1} & \texttt{10} & \texttt{1} & \texttt{01} & 2 & $1-z^2$\\
15 & \texttt{1101} & \texttt{10} & \texttt{1010} & \texttt{10} & 6 & $1-z^2+z^3-z^5$\\
16 & \texttt{1} & \texttt{11010010} & \texttt{1} & \texttt{00000000} & 24 & $1+z^2+z^3+z^5$\\
17 & \texttt{1} & \texttt{110} & \texttt{1} & \texttt{000} & 6 & $1+z$\\
18 & \texttt{11} & \texttt{100} & \texttt{10} & \texttt{010} & 6 & $1+z-z^3-z^4$\\
19 & \texttt{1} & \texttt{11010010} & \texttt{1} & \texttt{01101001} & 8 & $1-z^8$\\
20 & \texttt{11} & \texttt{100} & \texttt{11} & \texttt{000} & 3 & $1$\\
21 & \texttt{1} & \texttt{110} & \texttt{1} & \texttt{101} & 3 & $1-z^3$\\
\bottomrule
\end{tabular}
\end{center}
\end{appendices}

\begin{thebibliography}{1}
\bibitem{HJ}
K.~G. Hare and J.~Jankauskas,
\href{https://doi.org/10.1090/mcom/3570}{On Newman and Littlewood
polynomials with a prescribed number of zeros inside the unit disk},
\emph{Math. Comp.} \textbf{90} (2021), 831--870.
Numbering follows \href{https://arxiv.org/abs/1910.13994v1}{arXiv:1910.13994v1}.
\end{thebibliography}
\end{document}